\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Large prime factors of a uniform integer with an unknown upper bound},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\N}{\mathbb N}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\sv}[1]{\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\Pexp}{\mathcal P_y}
\newcommand{\Qexp}{\mathcal Q_y}
\newcommand{\Mexp}{\mathcal M_y}
\newcommand{\fl}[1]{\lfloor#1\rfloor}
\newcommand{\fr}[1]{\{#1\}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\dist}{dist}
\begin{document}
\begin{center}
{\LARGE\bfseries Large prime factors of a uniform integer\\[3pt]
with an unknown upper bound\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
We observe the prime factors larger than \(y\), with multiplicity,
of an integer chosen uniformly up to an unknown bound \(x\).
Can we simulate the corresponding part of a Poisson--Dirichlet
sequence using the same rule for every \(x\)? We compute the
least possible worst-case error in total variation, to first order
in \(1/\log y\), in both directions. The constants are different.
From the integer to the continuous model
the constant is \((1-\gamma)/(2-1/(2\log 2))\), approximately
\(0.330648\). In the reverse direction it lies between
\(0.1402230\) and \(0.1402237\). We give explicit randomizations and matching lower
bounds. We also determine the limiting distributions of the
shifts made by any asymptotically optimal rules, averaged in
shrinking intervals of logarithmic sizes. Both experiments
reduce to a single sum of logarithms.
The main discrepancy comes from integer parts at the upper edge
of its support. For the separate problem of testing two bounds
we also determine how much is lost by using just the event that
the observed product exceeds the smaller bound.
\end{abstract}

\setcounter{tocdepth}{1}
\tableofcontents
\clearpage
\section{What can be simulated without knowing the bound?}\label{sec:intro}

An integer is chosen uniformly from \(1,\ldots,x\). We are given its
prime factors exceeding a known threshold \(y\), repeated according to
multiplicity. The bound \(x\) is hidden. Suppose, for example, that the
list consists of a single prime \(p\). If \(y<p\le x\le y^2\), the
probability of this observation is
\[
                   \frac{\fl{x/p}}x
       =\frac1p F\big(\log(x/p)\big),\qquad
       F(z)=e^{-z}\fl{e^z}\quad(z\ge0).
\]
A continuous approximation replaces the last factor by one. When
\(x/p\) grows, this is a small relative error. When \(x/2<p\le x\),
the factor falls from one to one half as the ratio \(x/p\) increases towards two.
At \(x=2p\), the second possible integer \(2p\) joins \(p\)
and the factor jumps back to one. We ask how well a randomized operation on
the observation can remove these fluctuations, and how well another
operation can put them back. Neither operation has access to \(x/p\).

\subsection{Two experiments}

All logarithms are natural. We write \(f\sim g\) when \(f/g\to1\).
Throughout, \(y\ge2\) is real, \(L=\log y\), and \(x\) ranges over
all positive integers. Put \(u=\log x/L\).
For each \(y\) we compare the following families of laws, both indexed by \(x\).
\begin{itemize}
\item In \(\Pexp\), take \(N_x\) uniform on \(\{1,\ldots,x\}\)
and observe the multiset of \(\log p/L\) for the primes \(p>y\)
dividing \(N_x\), with multiplicities.
\item In \(\Qexp\), let \((V_i)_{i\ge1}\) have the
Poisson--Dirichlet distribution of parameter one. Observe the
multiset of the \(uV_i\) that exceed one.
\end{itemize}
One construction of the \(V_i\) is to rank in decreasing order the
numbers \(U_j\prod_{i<j}(1-U_i)\), with the \(U_i\) independent uniform
variables on \([0,1]\). Both observations are finite lists, possibly
empty. We give the lists their usual Borel structure by sorting them.

For two experiments \(\mathcal A=(A_x)\) and \(\mathcal B=(B_x)\) use
the following convention for deficiency and Le Cam distance
\cite{LeCam,Torgersen}
\begin{equation}\label{eq:deficiency}
 \delta(\mathcal A,\mathcal B)=\inf_K\sup_x\TV(KA_x,B_x),
 \qquad
 \Delta(\mathcal A,\mathcal B)=
 \max\{\delta(\mathcal A,\mathcal B),\delta(\mathcal B,\mathcal A)\}.
\end{equation}
Here \(\TV(\mu,\nu)=\sup_B|\mu(B)-\nu(B)|\). The infimum is over
Markov kernels from the first observation space to the second.
Thus \(K\) assigns to each input a probability distribution on
outputs, measurably in the input. It can use \(y\) and independent
randomness. The same \(K\) must work at every \(x\). This last
requirement gives the question its content, since at a specified \(x\)
one could just sample \(B_x\) from scratch.

\begin{thm}\label{thm:main}
Write \(\gamma\) for Euler's constant and put
\[
 C=1-\gamma,\qquad
 A=\frac{C}{2-1/(2\log2)}=0.33064835\ldots.
\]
There is an absolute constant \(E\), specified by
\eqref{eq:balance} below, with \(0.1402230<E<0.1402237\), such that
as \(y\to\infty\)
\begin{align}
 \delta(\Pexp,\Qexp)&=\frac{A}{L}
               +O\left(\frac{\sqrt{\log L}}{L^{3/2}}\right),\label{eq:a}\\
 \delta(\Qexp,\Pexp)&=\frac{E}{L}
               +O\left(\frac1{L^{3/2}}\right).\label{eq:e}
\end{align}
In particular the distance in \eqref{eq:deficiency} is given by
\eqref{eq:a} for all sufficiently large \(y\). The two leading
constants are unchanged if the parameter set is restricted to
\(y\le x\le y^2\).
\end{thm}

The upper bounds give one rule in each direction that works for
every decision problem. For instance, any procedure based on
\(\Qexp\) with loss in \([0,1]\) can be applied to the simulated
observation from \(\Pexp\), changing its risk at each \(x\) by
at most \((A+o(1))/L\). This follows by integrating the loss
against the two laws. The same statement holds after averaging over
an arbitrary prior on \(x\).

\subsection{Where the constants come from}

Both lists reduce exactly to the sum of their entries.
In the arithmetic experiment the sum determines the product
\[
               R_y(N_x)=\prod_{p>y}p^{v_p(N_x)},
\]
which in turn determines the list. In the continuous experiment
the conditional distribution of the list given its sum can be
generated independently of the parameter. We prove this in
Section~\ref{sec:laws}. The continuous sum has an atom at zero
and density
\begin{equation}\label{eq:introdensity}
       \omega(r)\rho(u-r)\qquad (1\le r\le u),
\end{equation}
where \(\omega\) and \(\rho\) are the Buchstab and Dickman
functions. In the range \(1<u\le2\) this density is simply \(1/r\).

Section~\ref{sec:arithmetic} gives a continuous version of the
arithmetic experiment with an exponentially small error in
\(\sqrt L\). On \(1<u\le2\) its density is
\(F(L(u-r))/r\). The average mass missing at the right edge is
governed by
\[
 \int_0^\infty (1-F(z))\,dz
     =\int_1^\infty\frac{\fr{t}}{t^2}\,dt=C.
\]
Here \(\fr{t}=t-\fl t\). One can do better than paying for
this entire mass. In the forward direction a useful rule moves
some observations to the right by \(\log 2/L\). Moving them too
far places outputs beyond the true bound. A lower bound comparing
these overshoots with the mass reached just inside the bound
determines \(A\). The proof allows all kernels, even those making
long jumps.

In the reverse direction we move observations to the left by
\(\log n/L\) for a random positive integer \(n\). The distribution
of \(n\) depends on the observed location. To describe the result,
write \(l_n=\log(1+1/n)\). For \(0\le p\le1\) let
\[
 G_p(z)=e^{-p l_n}\quad(\log n\le z<\log(n+1)),\qquad
 D(p)=\int_0^\infty(1-G_p(z))\,dz.
\]
The functions \(G_p\), set to zero on the negative half-line,
are distribution functions. For \(v=D(p)\) define
\[
       \phi(v)=\int_0^\infty [G_p-F]_+,\qquad
       \nu(v)=\int_0^\infty [F-G_p]_+,
       \qquad [b]_+=\max(b,0).
\]
There is a unique \(d\in(0,D(1)/2)\) satisfying
\begin{equation}\label{eq:balance}
            \phi(d)=\tfrac12\nu(2d),\qquad E=\phi(d).
\end{equation}
The two sides arise from tests with \(u\) near one and two,
respectively. To attain the bound, we choose \(p\) at the input
\(r\) so that \(\omega(r)D(p)=d\). This identity prevents a
first-order change in the density due to the variation of
\(\omega\) across the support. The extension to \(u>2\) has to
account for the variation of \(\rho\) as well.

The shifts just described are forced in an averaged sense.
For example, feed an asymptotically optimal forward rule a
one-prime list, choosing the prime with reciprocal weights
between \(y\) and \(y\log y\). With probability tending to one,
the output is a single point. On the original logarithmic scale,
the output minus the input converges in law to a random variable
taking just the values \(0\) and \(\log 2\), with probability
\(A/\log 2\) of the second. Theorem~\ref{thm:forced} treats
moving intervals in both directions.

\subsection{Two specified bounds}

There is a related question in which the statistician knows two
possible bounds \(x\le X\) and wants to distinguish them. Write
\(\mu_x\) for the law of the integer product \(R_y(N_x)\).
One test selects \(X\) when the product exceeds \(x\). With two
equally likely hypotheses, the gain in success probability of the
best test over this rule is half of
\begin{equation}\label{eq:excess}
        B_y(x,X)=\TV(\mu_x,\mu_X)-\mu_X((x,\infty)).
\end{equation}
Indeed the best test selects the second law on the set where it
has larger mass. In the continuous model the corresponding
threshold test is optimal, since all pre-existing mass in
\eqref{eq:introdensity} and at zero is nonincreasing in \(u\).

\begin{thm}\label{thm:binary}
With the supremum over all positive integer pairs \(x\le X\), put
\(B_y^*=\sup B_y(x,X)\). As \(y\to\infty\),
\[
           B_y^*=\frac C L-\frac{C\log L}{L^2}+O(L^{-2}).
\]
Every pair within \(o(L^{-2})\) of the supremum has
\(x\sim yL/(2C)\). Conversely, for every sequence \(x\sim yL/(2C)\)
the choice \(X=\lfloor x\sqrt y\rfloor\) achieves the supremum
to within \(o(L^{-2})\).
\end{thm}

Theorem~\ref{thm:profile} gives the dependence on the two bounds,
including the case \(X=2x\). Theorem~\ref{thm:lattice} identifies
a rounding term of order \(L^{-4}\) in \(B_y^*\).
The constant \(C\) in Theorem~\ref{thm:binary} measures a loss
from restricting the test. The constants \(A,E\) measure losses
from requiring a single randomization to work at all parameters.

\subsection{Relation to previous work}

Billingsley's theorem \cite{Billingsley,AK} gives convergence
of the ranked logarithms of prime factors, divided by \(\log x\),
to the Poisson--Dirichlet sequence. Arratia \cite{Arratia}
constructed a coupling of the full lists with expected sum of
absolute log errors \(O(\log\log x)\). Haddad and Koukoulopoulos
\cite[Theorem~1]{HK} proved the optimal bound \(O(1)\) for this
cost, before division by \(\log x\). Their construction also
couples different sizes. Haddad \cite[Theorem~3]{Haddad} gives
a comparison for probabilities of sets in terms of neighborhoods
of their boundaries. For the distinct prime factors of
a harmonic random integer, Bernal Ramirez, Torres-Flores and
Jaramillo \cite{BTJ} study a Wasserstein approximation by a
uniformly attenuated Poisson--Dirichlet law. An expected error in the
locations of the points permits small displacements of every
observation. Here the output law of a kernel is tested against
arbitrary measurable events, and the kernel only sees the part
of the input above the threshold.

Total variation also occurs in comparisons of prime
multiplicities with independent geometric variables, as discussed
in \cite[Section~1.5.2]{Arratia}. In that problem the primes
retained are the small ones. Our observation consists of all
the larger prime factors, and the criterion is the uniform
simulation error after randomization in each direction.
We use Le Cam's framework only through \eqref{eq:deficiency}
and elementary inequalities for measures.

The factorization leading to \eqref{eq:introdensity} comes from
the classical correlation densities of the Poisson--Dirichlet
process \cite{Watterson,Handa}. See also the conditioning
description in \cite{ABT}. The arithmetic approximation uses
de Bruijn's correction for smooth integers \cite{dB51} and
the rough number estimate of de Bruijn \cite{dB50} in the
form given by Fan \cite{Fan}. The precision we need for
smooth integers is absolute after division by the size of
the interval. We include a short derivation to keep track of
the integer parts at both ends of the range. We make no
claim of a new counting theorem for smooth or rough integers.
Our aim is to optimize the randomizations and the tests
once the arithmetic corrections are retained.

\section{Reduction of the continuous observation}\label{sec:laws}

Convolutions in this section are on the nonnegative half-line.
For functions we use Lebesgue measure. We write \(\delta_0\)
for unit mass at zero. Put \(g(t)=\ind_{t\ge1}/t\), with
\(g(0)=0\). The series below are locally finite because
\(g^{*m}\) is supported on \([m,\infty)\).

\begin{lem}\label{lem:convolution}
Define
\[
 \omega=\sum_{m\ge1}\frac{g^{*m}}{m!},\qquad
 \rho(t)=1+\sum_{m\ge1}\frac{(-1)^m}{m!}\int_0^t g^{*m}(z)\,dz.
\]
These are the Buchstab and Dickman functions. In particular
\begin{align}
 t\omega(t)&=1+\int_1^{t-1}\omega(z)\,dz &&(t\ge1),\label{eq:omega}\\
 \rho(t)&=1 &&(0\le t\le1),\nonumber\\
 -\rho'(t)&=a(t)=\rho(t-1)/t &&(t>1).\label{eq:rho}
\end{align}
An integral over an empty interval is zero. Set \(a=0\) on
\([0,1]\). As locally finite signed measures,
\begin{equation}\label{eq:inverse}
        (\delta_0+\omega(t)\,dt)*(\delta_0-a(t)\,dt)=\delta_0.
\end{equation}
\end{lem}

\begin{proof}
For \(m\ge2\), multiplying the convolution by the sum of its
arguments gives
\[
     t g^{*m}(t)=m\int_0^{t-1}g^{*(m-1)}(z)\,dz.
\]
For \(m=1\) the left side is \(\ind_{t\ge1}\).
Summing with the two choices of sign proves
\eqref{eq:omega} and \eqref{eq:rho}.
The two measures in \eqref{eq:inverse} have series with
coefficients \(1/m!\) and \((-1)^m/m!\), respectively, including
the unit masses. Multiplication of these series proves the identity.
\end{proof}

\begin{prop}\label{prop:stat}
In the continuous experiment the sum of the observations has law
\[
        Q_u=\rho(u)\delta_0+
             \ind_{1\le r\le u}\omega(r)\rho(u-r)\,dr.
\]
There is a single Markov kernel, independent of \(u\), recovering
the law of the full list from \(Q_u\).
\end{prop}

\begin{proof}
The factorial moment density of order \(m\) of the points \(uV_i>1\)
is
\[
        \ind_{\sum t_i\le u}\prod_{i=1}^m g(t_i).
\]
Here we sum over ordered tuples of distinct indices. This is
Watterson's formula \cite{Watterson}, in the form
\cite[Theorem~2.1, (2.3)]{Handa} with \(\alpha=0\) and
\(\theta=1\), followed by scaling. The case \(u=0\) is immediate.
The use of \(t_i\ge1\) in a density in place of \(t_i>1\) is immaterial.

For a symmetric test of the \(m\) points on the event that
exactly \(m\) are present, integrate the test against
\begin{equation}\label{eq:janossy}
    \frac1{m!}\ind_{\sum t_i\le u}\,
           \rho\Big(u-\sum_i t_i\Big)\prod_{i=1}^m g(t_i)\,dt_i .
\end{equation}
Indeed, after selecting the ordered \(m\)-tuple, exclude each
additional point by inclusion--exclusion. Integrating out \(j\)
additional points gives the \(j\)-th term defining \(\rho\) at the
remaining mass, including the coefficient \((-1)^j/j!\).
The sum is finite and the factor \(1/m!\) removes the order of
selection. This also proves that \(\rho(u)\) is the probability
of an empty list. Summing \eqref{eq:janossy} at fixed total \(r>0\)
gives the density in the proposition.

For the reverse kernel, output the empty list at zero. At \(r>1\)
choose \(m\ge1\) with probabilities \(g^{*m}(r)/(m!\omega(r))\).
If \(m=1\), output \(r\). Otherwise draw \(t_1,\ldots,t_{m-1}\)
with density
\[
       \frac{g(t_1)\cdots g(t_{m-1})g(r-t_1-\cdots-t_{m-1})}
              {g^{*m}(r)}
\]
on the positive orthant, complete the sum to \(r\), and sort.
Only positive denominators are used. The value of the kernel
at \(1\) is arbitrary. This produces \eqref{eq:janossy} for all \(u\).
\end{proof}

We will use elementary bounds, collected here to make the later
numerical comparisons transparent. For a function \(f\) on an
interval \(I\), write \(\Var_I(f)\) for its total variation as a
function, and use \(f'\) for the derivative almost everywhere.

\begin{lem}\label{lem:bounds}
The function \(\rho\) is nonnegative and nonincreasing. For \(t>1\),
\[
       t\rho(t)=\int_{t-1}^t\rho(v)\,dv,\qquad
       \rho(t)\le a(t),\qquad \rho(t)\le e^{1-t}.
\]
On \([1,2]\), \(\omega(t)=1/t\), and
\[
     \tfrac12\le\omega(t)\le0.568\quad(t\ge2),\qquad
     \int_2^\infty|\omega'(t)|\,dt<0.11.
\]
On their respective closed half-lines \([0,\infty)\) and
\([1,\infty)\), the functions \(\rho,\omega\) are Lipschitz.
Their first derivatives have integrable absolute value and
bounded variation, taking one-sided values at the breaks.
\end{lem}

\begin{proof}
Nonnegativity follows from Proposition~\ref{prop:stat}. The
integral identity follows by differentiation and equality at one.
Equation~\eqref{eq:rho} gives monotonicity and then
\(\rho(t)\le\rho(t-1)/t=a(t)\), proving the exponential bound.
The assertions about the derivative follow from \eqref{eq:rho}
since \(a\) is decreasing for \(t>1\).

For \(2\le t\le3\), equation~\eqref{eq:omega} gives
\(\omega(t)=(1+\log(t-1))/t\). Its maximum is \(1/v<0.568\)
where \(v\log v=1\). The bounds on this interval propagate by
\[
       t\omega(t)=3\omega(3)+\int_3^t\omega(s-1)\,ds\quad(t\ge3).
\]
The variation on \([2,3]\) is less than \(0.072\).
For \(M>3\),
\[
 \int_3^M|\omega'(t)|\,dt
 \le\frac13\int_3^M\int_{t-1}^t|\omega'(s)|\,ds\,dt
 \le\frac13\int_2^M|\omega'(s)|\,ds.
\]
This proves the bound on the integral. Finally
\(t\omega'(t)=\omega(t-1)-\omega(t)\) for \(t>2\) gives
boundedness and bounded variation of the derivative there.
\end{proof}

\section{An arithmetic model with a moving edge}\label{sec:arithmetic}

The integer part in the one-prime example has an exact place
in the continuous density. It is convenient to cut off its
exponentially small tail. Define for \(z\ge0\)
\[
 \psi(z)=1-F(z),\qquad B(t)=\int_0^t\psi(z)\,dz,\qquad
 J(t)=t-B(t)=\int_0^t F(z)\,dz.
\]
Thus \(0\le\psi(z)\le\min(1/2,e^{-z})\), and integration between
successive integers gives
\begin{equation}\label{eq:J}
 J(t)=\sum_{j=1}^{\fl{e^t}}\frac1j-e^{-t}\fl{e^t},\qquad
 B(\infty)=C.
\end{equation}
For \(s\ge0\) put
\begin{equation}\label{eq:DL}
    \eta_L(s)=\ind_{s<1}\psi(Ls),\qquad
    D_L(s)=\rho(s)-\eta_L(s)+(a*\eta_L)(s).
\end{equation}
The subscript distinguishes this function from the mean \(D(p)\)
in Section~\ref{sec:intro}. In particular \(D_L(s)=F(Ls)\) for
\(0\le s<1\), and \(D_L(1)=1\).

\begin{prop}\label{prop:model}
For \(u\ge1\) the formula
\begin{equation}\label{eq:Mu}
       M_u=D_L(u)\delta_0+
           \ind_{1\le r\le u}\omega(r)D_L(u-r)\,dr
\end{equation}
defines a probability law. Put \(M_u=\delta_0\) for \(0\le u<1\)
and let \(\Mexp=(M_{\log x/L})_{x\in\N}\). For some absolute \(c>0\),
\[
          \Delta(\Pexp,\Mexp)\ll e^{-c\sqrt L}.
\]
In addition, \(D_L\) is nonincreasing on \([1,\infty)\).
\end{prop}

\begin{proof}[Normalization and monotonicity]
All terms of \eqref{eq:Mu} are nonnegative. Since
\(\rho(s)=1-\int_0^s a(v)\,dv\), equation~\eqref{eq:DL} reads
\[
       D_L=(\delta_0-a(t)\,dt)*(1-\eta_L).
\]
By \eqref{eq:inverse}, \(D_L+\omega*D_L=1-\eta_L\), which
is one on \([1,\infty)\). On that half-line the convolution term
in \eqref{eq:DL} is locally absolutely continuous. The function
\(a\) jumps up by one at \(1\) and is decreasing thereafter.
Consequently, almost everywhere on \(s>1\),
\[
           D_L'(s)\le-a(s)+\eta_L(s-1)\le0.
\]
For \(1<s<2\) this uses \(a(s)=1/s\) and \(\psi\le1/2\).
For \(s>2\) the last summand vanishes.
\end{proof}

\subsection{Smooth factors and reciprocal weights}

Call an integer \(y\)-smooth if all its prime factors are at most
\(y\), and \(y\)-rough if they are all larger than \(y\).
The number one belongs to both classes. Denote the corresponding
counts up to a real \(b\) by \(\Psi(b,y)\) and \(\Phi(b,y)\).

\begin{lem}\label{lem:counts}
There is an absolute \(c_0>0\) such that, uniformly for \(b\ge1\),
\begin{equation}\label{eq:smooth}
       \frac{\Psi(b,y)}b=D_L\left(\frac{\log b}L\right)
                              +O(e^{-c_0\sqrt L}).
\end{equation}
For \(b\ge y\) one has uniformly
\begin{equation}\label{eq:rough}
       \Phi(b,y)=\frac1L\int_y^b\omega\left(\frac{\log v}L\right)dv
                              +O(b e^{-c_0\sqrt L}).
\end{equation}
\end{lem}

Equation~\eqref{eq:rough} follows from the unconditional part of
Fan's Corollary~1.2 \cite{Fan}, after the substitution \(v=y^t\)
in his integral for \(\mu_y\). His error after division by \(b\)
is bounded by \(4.434084\,L^{-3/4}\exp(-\sqrt{L/6.315})\),
so we may decrease \(c_0\) to use it in both estimates.
For \eqref{eq:smooth} the
untruncated version of \(D_L\) is de Bruijn's
\(\Lambda(b,y)/b\) \cite[(2.9)--(2.10)]{dB51}, written by
integration by parts with the right-hand convention at integers.
The resulting formula is given explicitly in
Gorodetsky \cite[(4.2)]{Gor}. For a strong relative approximation
due to Saias \cite{Saias}, see Hildebrand and Tenenbaum
\cite[Theorem~1.8]{HT}. The following
argument for the absolute estimate uses only the classical prime
number theorem with its exponential remainder.

\begin{proof}[Proof of \eqref{eq:smooth}]
Put \(s=\log b/L\). For \(s<1\) the equality is exact.
For \(s>\sqrt L\), Rankin's bound at exponent \(1-1/L\) gives
\[
       b^{-1}\Psi(b,y)\le e^{-s}
              \prod_{p\le y}(1-p^{-1+1/L})^{-1}\ll Le^{-s}.
\]
The product differs by a bounded factor from that at exponent
one, by \(\sum_{p\le y}(\log p)/p\ll L\) and Mertens' theorem.
The exponential bound for \(\rho\) in Lemma~\ref{lem:bounds} and
\eqref{eq:DL} give \(D_L(s)\ll e^{-s}\) for \(s\ge2\).

For \(1\le s\le\sqrt L\) use the measure
\(\sigma=\sum_{y<p\le b}p^{-1}\delta_{\log p/L}\).
Inclusion--exclusion on primes \(p>y\) gives the sum over
\(m\ge0\) of
\begin{equation}\label{eq:countintegral}
 \frac{(-1)^m}{m!}
   \int_{\sum t_i\le s}
         F\big(L(s-\textstyle\sum t_i)\big)\prod_{i=1}^m d\sigma(t_i)
\end{equation}
with equal primes initially forbidden. This counts multiples of
each squarefree product with its exact integer part. Removing the
restriction costs at most
\(\frac12\exp(\sigma([1,s]))\sum_{p>y}p^{-2}\), by summing over
pairs of equal indices.

On every subinterval of \([1,s]\) the measures \(\sigma\) and
\(dt/t\) differ in mass by \(O(e^{-c_1\sqrt L})\) for some \(c_1>0\),
by partial summation of the prime number theorem. Both have total
mass at most \(\log s+O(1)\). For fixed other coordinates the
variation in any one coordinate of the integrand, including its
cutoff, is \(O(1+Ls)\). Indeed the jumps of \(F\) up to \(Ls\)
sum to \(O(1+Ls)\) and the absolute derivative between jumps is
at most one. Replacing one measure at a time and summing the
bounds with the weights \(1/m!\) therefore costs at most
\[
          O\big((1+Ls)s e^{-c_1\sqrt L}\big).
\]
The continuous series is exactly
\((\delta_0-a(t)\,dt)*F(L\,\cdot\,)\) at \(s\), by
Lemma~\ref{lem:convolution}. Replacing \(F(Lv)\) by \(1-\eta_L(v)\)
changes it by at most \(2e^{-L}\), since \(\int a=1\).
This proves \eqref{eq:smooth}, after decreasing the exponent constant.
\end{proof}

\subsection{A single pair of changes of observation space}

\begin{proof}[Proof of the distance bound in Proposition~\ref{prop:model}]
Realize the prime observation as its integer product. Map \(1\)
to \(0\) and conversely. For the remaining observations partition
\([1,\infty)\) into half-open intervals of length
\(h=\exp(-c_0\sqrt L/3)\), starting at one. From a \(y\)-rough
integer \(e>1\), draw uniformly in the cell containing
\(r_e=\log e/L\). From a point of a cell, draw a \(y\)-rough
integer \(e>1\) in that cell with weights \(1/e\).

For each cell \(I\), equation~\eqref{eq:rough} gives
\begin{equation}\label{eq:cell}
        \sum_{r_e\in I}\frac1e
             =\int_I\omega(r)\,dr+O((1+Lh)e^{-c_0\sqrt L}).
\end{equation}
Indeed, use partial summation between the endpoints on the
original scale. Endpoint choices change the result by \(O(1/y)\).
The sum is over the rough integers specified above. Since
\(\omega\ge1/2\) on this half-line, all cells are nonempty for
large \(y\). Use arbitrary outputs on empty cells otherwise.

For \(x\le y\) there is nothing to prove. For \(x>y\) one has
\begin{equation}\label{eq:pointmass}
     \mu_x(e)=\frac{\Psi(x/e,y)}x\quad(e\le x,\ e\text{ rough}),
\end{equation}
so \eqref{eq:smooth} handles the atom and gives, for each \(e>1\),
the weight \(D_L(u-r_e)/e\) with error
\(O(e^{-c_0\sqrt L}/e)\). Here and below \(D_L\) is zero at
negative arguments. It suffices to sum on the cells meeting
\([u-\sqrt L,u]\). On the continuous side the lower tail costs
\(O(e^{-\sqrt L})\) by the decay of \(D_L\). On the discrete
side it requires that \(S_y(N_x)=N_x/R_y(N_x)\) be at least
\(y^{\sqrt L}\). We have
\begin{equation}\label{eq:smoothmoment}
    \E S_y(N_x)^{1/L}
       \le \prod_{p\le y}\frac{1-p^{-1}}{1-p^{-1+1/L}}\ll1.
\end{equation}
To see the inequality, expand each prime-power weight in
indicators of divisibility. The coefficients are nonnegative
and \(\Prb(d\mid N_x)\le1/d\). Markov's inequality gives the
same tail bound.

There are \(O(1+\sqrt L/h)\) remaining cells, each of reciprocal
mass \(O(h)\). Replacing \(D_L(u-r)\) by a common value in each
cell costs \(O(h(1+L))\) in the sum or the integral. Indeed
\(\Var_\R(D_L)\ll1+L\) by the variation of \(F\) up to \(L\)
and monotonicity on \([1,\infty)\). The oscillation of \(\omega\)
over a cell costs \(O(h(1+\sqrt L))\) in total, by its Lipschitz
bound. With both functions constant on cells the required
comparison in either direction is just the mass comparison
\eqref{eq:cell}, with the same oscillation allowance. Adding
the errors proves the proposition.
\end{proof}

The triangle inequality for deficiencies follows by composing
kernels and using contraction of total variation. Thus for the
rest of the proof of Theorem~\ref{thm:main} we may replace
\(\Pexp\) by \(\Mexp\). We can also work with all real \(u\ge1\),
including when the range is restricted to \([1,2]\).
Indeed each such \(u\) is within \(O(1/(yL))\) of a parameter
arising from an integer in the same range, by rounding \(y^u\)
inwards. For \(u,v\ge1\),
\begin{equation}\label{eq:interpolation}
    \TV(M_u,M_v)+\TV(Q_u,Q_v)\ll (1+L)|u-v|.
\end{equation}
For the densities use the \(L^1\) translation bound by variation,
extending \(\rho\) and \(D_L\) by zero to the negative half-line.
The atom is determined by the total mass. The parameters below
one just repeat the law at one.

\subsection{An expansion uniform up to the first threshold}

Put \(t=L(u-1)\) for \(u>1\). Uniformly in that range,
\begin{align}
 M_u\{0\}&=\rho(u)+L^{-1}B(t)a(u)+O(L^{-2}),\label{eq:expandatom}\\
 \frac{dM_u}{dr}
    &=\omega(r)\left(\rho(u-r)+\frac C L a(u-r)
                    -\psi(L(u-r))\right)+O_{L^1}(L^{-2})
                   \quad(1\le r\le u).\label{eq:expanddensity}
\end{align}
The last error has absolute integral \(O(L^{-2})\).
In \((a*\eta_L)(u)\), replace \(a(u-v)\) by \(a(u)\)
where \(u-v>1\), using the bounded derivative on that open
half-line and \(\int v\eta_L(v)\,dv\ll L^{-2}\). The remaining
mass of \(\eta_L\) on \(0\le v<u-1\) equals \(B(t)/L\) up to
\(O(e^{-L}/L)\). This proves \eqref{eq:expandatom}.
For \eqref{eq:expanddensity} extend \(a\) by zero to negative
arguments. Its variation on the whole line is bounded, so
\[
 \int_{\R}\abs{(a*\eta_L)(s)-(C/L)a(s)}\,ds
 \le \Var_\R(a)\int_0^1 v\eta_L(v)\,dv+O(e^{-L}/L).
\]
Replacing \(\eta_L(s)\) by \(\psi(Ls)\) on \(s\ge0\) costs at most
\(e^{-L}/L\). This proves the expansion. In particular the signed
change in the interior has order \(1/L\), the same order as the
mass of the oscillation at the edge.

\section{Removing the integer parts}\label{sec:forward}

Let
\[
       w=\log2,\qquad b_*=\frac1{2w},\qquad
       p=\frac A w,\qquad \beta=b_*^{-1}-1.
\]
The identities responsible for the constant are
\begin{equation}\label{eq:forwardid}
 J(v)\ge b_*v\quad(v\ge0),\qquad B(v)\le\beta J(v),\qquad
                C-pB(w)=A.
\end{equation}
In fact \(J\) is concave between successive logarithms of integers,
and \(J(\log n)=\sum_{j=2}^n1/j\). Equality in the first
inequality holds at \(w\). The following increments are sufficient,
since \(1/3>b_*\log(3/2)\) and \(1/(n+1)\ge b_*/n\) for \(n\ge3\).
The last equality uses \(B(w)=w-1/2\).

\subsection{Why overshooting costs something}

Let \(K\) simulate \(Q_u\) from \(M_u\) on \(1\le u\le2\) and let
\(D_0\) be \(L\) times its supremal error there. We can assume
\(D_0\le1\), as a larger value already proves the lower bound.
Use the coordinates \(t=L(u-1)\), \(s=L(r-1)\), and denote
the isolated atom by \(\star\). For the moment scale both
probability measures by \(L\). On the non-atomic part the two
densities are exactly
\begin{equation}\label{eq:local}
   F(t-s) f(s)\ind_{0\le s\le t},
    \qquad f(s)\ind_{0\le s\le t},\qquad
       f(s)=\frac{1}{1+s/L}.
\end{equation}
The atom has the remaining mass in each measure.
At \(t=0\) both laws are concentrated there. Consequently
\(LK_\star([0,\infty))\le D_0\).

For \(0\le t\le T\le L\) write
\[
       O_t=\int_0^t f(s)F(t-s)K_s((t,\infty))\,ds.
\]
This counts outputs beyond the possible range that arise from a
non-atomic input. Testing the full desired interval \([0,t]\)
gives
\begin{equation}\label{eq:overshoot}
        O_t\le 2D_0-\int_0^t f(s)\psi(t-s)\,ds
             \le 2D_0-B(t)+O(T/L).
\end{equation}
Indeed one \(D_0\) is the permitted shortage on the interval
and the other bounds what can come from the atom.

A second test asks for an output in
\([\max(0,t-S),t]\), where \(0<S<T\). Integrate this test over
\(0\le t\le T\). Its target mass is
\(\int_0^T f(s)m_s\,ds\), where \(m_s=\min(S,T-s)\).
The atom supplies at most \(SD_0\) by Fubini.
Fix an input \(s\) and an output \(v\in[0,T]\).
The contribution after integration in \(t\), with the input
weight \(f(s)\) omitted, is
\[
       \int_s^T F(t-s)\ind_{v\le t\le v+S}\,dt.
\]
For \(v\le s\) this is at most \(J(m_s)\). For \(v>s\), put
\(c=v-s\). The integral is at most
\[
 J(c+m_s)-J(c)=m_s-B(c+m_s)+B(c)
                  \le J(m_s)+\beta J(c).
\]
The key point is that \(J(c)\) is precisely the contribution
of this input and output to the integrated overshoot. Outputs
outside \([0,T]\) give no gain in this test. On integrating over
all inputs and outputs we obtain
\begin{equation}\label{eq:twoevents}
       \int_0^T f(s) B(m_s)\,ds
              \le (T+S)D_0+\beta\int_0^T O_t\,dt.
\end{equation}
By \eqref{eq:overshoot} and \(C-B(t)\le e^{-t}\),
\[
   C-D_0\le\beta(2D_0-C)+O(S/T+T/L+e^{-S}+1/T).
\]
Taking \(S=\log L\) and \(T=\sqrt{L\log L}\) gives
\(D_0\ge C/(2-b_*)-O(\sqrt{(\log L)/L})\).
This proves the lower bound in \eqref{eq:a}. It explains the
choice of the shift \(w\) in the rule below. Of all positive
shifts it minimizes the ratio of the overshoot \(J(c)\) to
the length \(c\).

\subsection{A common randomization for every bound}

Write \(I_L=[1,1+w/L]\). Use these three steps, in order.
\begin{enumerate}
 \item At the atom, output a uniform point of \(I_L\) with
 probability \(A/L\), and the atom otherwise. Stop.
 \item At \(1\le r\le2\), with probability \(A/(rL)\) output
 a uniform point of \(I_L\) and stop.
 \item For any remaining input \(r\), output \(r+w/L\)
 with probability \(p\) and \(r\) otherwise.
\end{enumerate}
These probabilities are in \([0,1]\) for large \(L\).
The second step compensates for the variation of \(1/r\) under
the shift. We estimate the mass missing from the target. For
probability laws this equals their total variation distance.

\sv{At the first threshold}
For \(u\le1\) the error is \(A/L\).
For \(0<t=L(u-1)\le2\log L\) use \eqref{eq:local}. The following
calculations are in units of \(1/L\), so the error to be proved
is \(A\) in these units. Replacing \(f\) by one changes the
masses by \(O((1+t)^2/L)\). This also covers ignoring step two
and replacing the mass supplied to \(I_L\) by the atom by \(A\),
since the input signal has probability at most \(t/L\).
The shortage at the atom is \([A-B(t)]_+\) up to this error.
On \(0\le s\le t\) the output density in these units becomes
\[
         (1-p)F(t-s)+p\ind_{s\ge w} F(t-s+w)+p\ind_{s<w}.
\]
It is at most one. The integral of its deficit from one is
\(B(t)-pB(\min(t,w))\). The sum of the shortages is at most \(A\)
by \eqref{eq:forwardid} and \(B(w)<A\).
Thus the scaled error here is at most \(A+O((\log L)^2/L)\).

\sv{Beyond the first threshold}
Assume \(t\ge2\log L\). We continue to measure mass in units
of \(1/L\), with errors \(O(1/L)\) in these units. Use
\eqref{eq:expandatom}--\eqref{eq:expanddensity}.
At the atom the excess is \(Ca(u)-A\rho(u)\ge0\).
On \(I_L\) the integrated shortage is
\begin{equation}\label{eq:leftshort}
   A\left[\rho(u-1)-\rho(u)-
       \int_1^{\min(2,u)} \rho(u-r)\frac{dr}{r^2}\right]_+ .
\end{equation}
Indeed the shift removes a fraction \(p\) of density
\(\rho(u-1)+O(1/L)\) on this interval and cannot bring any
points in. Steps one and two supply uniform density there.
In computing their contributions it suffices to use \(Q_u\)
as input since the resampling probabilities are \(O(1/L)\)
and \(\TV(M_u,Q_u)\ll1/L\). The term in \(\psi\) on \(I_L\)
is \(O(e^{w-t})\).

On \(1+w/L<r\le u\), first omit the term in \(-\psi\).
The excess density, multiplied by \(L\), is
\begin{equation}\label{eq:forwardexpansion}
    (C-A)\omega(r)a(u-r)
       -A\big(\omega'(r)+\ind_{r\le2}/r^2\big)\rho(u-r)
       +O_{L^1}(1/L).
\end{equation}
For example, translating the uncorrected density to the right
contributes
\(-pw(\omega'(r)\rho(u-r)+\omega(r)a(u-r))\).
Step two accounts for the term in \(1/r^2\).
For clarity about the error, the function
\(\omega(r)\rho(u-r)\) on \([1,u]\) has derivative of uniformly
bounded variation by Lemma~\ref{lem:bounds} and the product rule.
For an absolutely continuous function \(H\) on that interval,
\[
 \int_{1+h}^u |H(r-h)-H(r)+h H'(r)|\,dr
       \le \tfrac12 h^2\Var_{[1,u]}(H')
\]
for \(0<h<u-1\). This follows by integrating the translation
inequality for \(H'\). The terms already carrying \(1/L\)
need only the first-order translation bound, since their
coefficient functions have bounded variation. This justifies
\eqref{eq:forwardexpansion} also when a shift crosses \(2\).

The omitted term increases the shortage by at most
\begin{equation}\label{eq:rightshort}
  \omega(u)\left((1-p)C+p\int_w^\infty\psi(z)\,dz\right)
                         = A\omega(u)
\end{equation}
up to the same error. In fact in the shifted contribution
\(\psi(z)\) is replaced by \(\psi(z+w)\), where \(z=L(u-r)\).
To freeze \(\omega\) at \(u\) use \(\int_0^\infty(1+z)\psi(z)\,dz
<\infty\). Outside the target support there is no shortage.

Since \(C>A\), the deficit in \eqref{eq:forwardexpansion}
apart from its remainder is bounded in integral by
\(A\int_2^u[\omega']_+\rho(u-r)\,dr\), interpreted as zero
for \(u\le2\). We can add this bound to
\eqref{eq:leftshort} and \eqref{eq:rightshort}, as the positive
part is subadditive.
For \(1<u\le2\) the resulting bound divided by \(A\) is
\[
               1/u+[1/u+\log u-1]_+\le1.
\]
For \(u\ge2\) the integral subtracted in \eqref{eq:leftshort}
is at least \(\rho(u-1)/2\), and
\[
      [\rho(u-1)/2-\rho(u)]_+\le\tfrac12-\rho(2)<0.194.
\]
To check this on \([2,3]\), the expression inside the positive
part is decreasing by \(2v(1-\log v)\le v+1\) for \(v=u-1\ge1\).
Beyond three use \(\rho(2)/2<1/2-\rho(2)\).
By Lemma~\ref{lem:bounds} the sum divided by \(A\) is then
at most \(0.194+0.568+0.11<1\). This proves the upper bound
in \eqref{eq:a}, with error \(O((\log L)^2/L^2)\) in the
original units.

\section{Restoring the jumps requires two tests}\label{sec:reverse}

In the reverse problem a distribution function arises naturally.
For instance, with an input density equal to one up to an unknown
endpoint, a nonnegative shift to the left with distribution
function \(G\) gives density \(G(z)\) at distance \(z\) from the
endpoint, away from the lower boundary. The desired density
\(F(z)\) decreases on each \([\log n,\log(n+1))\). An increasing
function cannot match this decrease. Our test uses the part of
each interval where the discrepancy has a prescribed sign.

\subsection{The two errors of a step function}

Retain the notation \(G_p,D,\phi,\nu\) of Section~\ref{sec:intro}.
The crossing of \(F\) and \(G_p\) in the \(n\)-th interval occurs
at \(\log n+p l_n\). Consequently
\begin{align}
 D(p)&=\sum_{n\ge1}l_n(1-e^{-p l_n}),\label{eq:D}\\
 N(p):=\nu(D(p))&=\sum_{n\ge1}\left(1-(1+p l_n)e^{-p l_n}\right),
                  \label{eq:N}\\
 V(p):=\phi(D(p))&=C-D(p)+N(p).\label{eq:V}
\end{align}
The series and their first two derivatives converge uniformly
for \(0\le p\le1\). In particular \(D'(p)>0\), \(N'(p)=pD'(p)\),
and
\begin{equation}\label{eq:derivatives}
       \nu'(v)=D^{-1}(v),\qquad
       \phi'(v)=D^{-1}(v)-1\qquad (0<v<D(1)).
\end{equation}
Thus \(\nu\) is strictly increasing and convex, and \(\phi\)
is strictly decreasing. We have \(V(1)=0\) since the step
function then takes the lower endpoint of the range of \(F\)
in each interval.

\begin{lem}\label{lem:numbers}
Equation~\eqref{eq:balance} has a unique solution \(d\) in
\((0,D(1)/2)\). With \(K_0(v)=v\nu'(v)-\nu(v)\),
\[
 \begin{gathered}
 0.3483471<d<0.3483479,\qquad 0.1402230<E<0.1402237,\\
 D'(p)>0.55\quad(0\le p\le1),\qquad K_0(2d)>0.316.
 \end{gathered}
\]
\end{lem}

The interval estimates are proved in Appendix~\ref{sec:constants}.
They include a sign change in \eqref{eq:balance}, so uniqueness
follows from \eqref{eq:derivatives}.

\subsection{A test for unrestricted kernels}

Take a kernel \(T\) from \(Q_u\) to \(M_u\) and assume its
error is at most \(D_0/L\) on \(1\le u\le2\), with \(D_0\le1\).
Define
\[
             m(u)=L\big((TQ_u)\{0\}-\rho(u)\big).
\]
This function is nondecreasing on \([1,2]\), because
\begin{equation}\label{eq:atommono}
      \frac{m(u)}L=-\rho(u)(1-T_0\{0\})
                        +\int_1^u T_s\{0\}\frac{ds}s .
\end{equation}
The monotonicity is a restriction on all simulations, regardless
of the distance over which the kernel moves the other observations.

For a fixed \(p\in(0,1)\) put
\[
    g_p(z)=
    \begin{cases}
     p-\ind_{F(z)>G_p(z)},&z\ge0,\\
     0,&z<0,
    \end{cases}
    \qquad I_p(z)=\int_{-\infty}^z g_p(v)\,dv.
\]
On each \([\log n,\log(n+1))\) the negative part comes first and
the integral is zero. In particular \(I_p\le0\), and
\begin{equation}\label{eq:primitive}
   |I_p(z)|\le2e^{-z}\quad(z\ge0),\qquad
   \int_0^\infty g_p(z)F(z)\,dz=-(1-p)N(p)-pV(p).
\end{equation}
The last integral is improper. Subtract \(G_p\) on complete
intervals and use \(l_n\to0\) on the last interval.

\begin{lem}\label{lem:dual}
For \(1\le a_0<b_0\le2\), \(c\in[p-1,p]\), let
\(\langle f\rangle\) denote the average over this interval and
\(h=b_0-a_0\). Then
\begin{equation}\label{eq:dualbound}
 D_0\ge
 \left\langle\frac{(1-p)N(p)+pV(p)}u+
                  c\big(m(u)-C/u\big)\right\rangle
                -O\left(\frac1{hL}\right).
\end{equation}
\end{lem}

\begin{proof}
At parameter \(u\), test the output with value \(c\) at zero and
\(g_p(L(u-r))\) at \(r\ge1\). The oscillation is at most one.
Hence its integral against \(TQ_u-M_u\), multiplied by \(L\), is
at most \(D_0\). The test is allowed to depend on \(u\) since it
bounds an error separately at each parameter.

First restrict \(TQ_u\) to \(r\ge1\), allowing atoms in this
range. We claim
\begin{equation}\label{eq:positiveprimitive}
  L\int_{a_0}^{b_0}\int_{r\ge1}g_p(L(u-r))\,d(TQ_u)(r)\,du
                 \ge -O(1/L).
\end{equation}
For fixed input \(s\in[1,b_0]\) and output \(r\ge1\), integration
over \(u\) from \(\max(a_0,s)\) to \(b_0\) gives
\[
 I_p(L(b_0-r))-I_p(L(\max(a_0,s)-r))\ge I_p(L(b_0-r)),
\]
including the factor \(L\). Integrate this inequality against
\(T_s(dr)\,ds/s\). For the atom of input, integrate by parts
against \(\rho(u)\) from \(a_0\) to \(b_0\). The upper endpoint
gives \(\rho(b_0)I_p(L(b_0-r))\), the lower endpoint contributes
nonnegatively, and the integral involving \(\rho'\) is
\(O(1/L)\) uniformly in \(r\) by \eqref{eq:primitive}.
The combined endpoint terms are at least
\[
            \int_{r\ge1} I_p(L(b_0-r))\,d(TQ_{b_0})(r)\ge -O(1/L).
\]
Indeed \(\TV(TQ_{b_0},M_{b_0})\le1/L\) and the continuous
density of \(M_{b_0}\) is at most one. This proves
\eqref{eq:positiveprimitive}.

For the target density, let \(t=L(u-1)\).
Changing variables, its scaled contribution is
\[
 \int_0^t\frac{g_p(z)F(z)}{u-z/L}\,dz
       =-\frac{(1-p)N(p)+pV(p)}u+O(e^{-t}+1/L).
\]
To see the error, the improper tail of \(g_pF\) at \(z\ge0\)
is \(O(e^{-z})\) by \eqref{eq:primitive} and
\(|1-F(z)|\le e^{-z}\). Integrate by parts against
\(1/(u-z/L)\), whose derivative is at most \(1/L\) here.
The scaled difference of atomic masses is
\(m(u)-C/u+O(e^{-t}+1/L)\) by \eqref{eq:expandatom}.
Averaging proves \eqref{eq:dualbound}.
\end{proof}

Take \(h=L^{-1/2}\).
If \(m(3/2)\le d\), use the interval \([1,1+h]\),
\(p=D^{-1}(d)\), \(c=p-1\).
The sign of \(c\) and \eqref{eq:atommono} allow us to
replace \(m\) by \(d\) in the lower bound. We get
\[
    D_0\ge (1-p)N(p)+pV(p)+(p-1)(d-C)-O(L^{-1/2})
                   =E-O(L^{-1/2}).
\]
If \(m(3/2)>d\), take \([2-h,2]\), \(p=D^{-1}(2d)\),
\(c=p\). This time
\[
    D_0\ge \tfrac12\big((1-p)N(p)+pV(p)\big)
                   +p(d-C/2)-O(L^{-1/2})
           =\tfrac12 N(p)-O(L^{-1/2}).
\]
By \eqref{eq:balance} this gives the same lower bound.
This completes the proof of the lower estimate in \eqref{eq:e}.

\section{A shift adapted to the Buchstab density}\label{sec:transport}

We now construct a rule attaining the reverse bound.
At the atom stay put. At \(r\ge1\), sample \(W\) of distribution
function \(G_{p(r)}\) where
\begin{equation}\label{eq:mean}
          p(r)=D^{-1}(d/\omega(r)),\qquad
          \omega(r)\E(W\mid r)=d.
\end{equation}
Subtract \(W/L\) from \(r\), sending a result below one to
the atom. The range of \(D\) contains \([d,2d]\), so the
rule is defined everywhere. Write \(U_u\) for the resulting law
from \(Q_u\). The goal is to approximate \(M_u\).

\subsection{The transported density}

Set \(w_n=\log n\) and \(f_n(r)=\omega(r)\Prb(W=w_n\mid r)\).
The probabilities are \(e^{-p(r)l_1}\) for \(n=1\) and
\(e^{-p(r)l_n}-e^{-p(r)l_{n-1}}\) for \(n\ge2\).
On \([1,\infty)\) we have
\begin{equation}\label{eq:reg}
  \norm{f_n}_\infty+\norm{f_n'}_\infty+\norm{f_n'}_1+
                 \Var(f_n')\ll n^{-2}.
\end{equation}
Indeed the difference defining a probability and its first two
derivatives in \(p\) satisfy this bound in supremum norm by
\(l_{n-1}-l_n\ll n^{-2}\). As a function of \(\omega\), the
map in \eqref{eq:mean} has bounded first and second derivatives
on \([1/2,1]\) by Lemma~\ref{lem:numbers} and \eqref{eq:D}.
Now use Lemma~\ref{lem:bounds} and the product rule.
In particular
\begin{equation}\label{eq:flux}
           \sum_n f_n=\omega,\qquad
           \sum_n w_n f_n=d,\qquad
           \sum_n w_n f_n'=0\quad\text{almost everywhere}.
\end{equation}

The case \(u\le1\) is exact. When \(0<t=L(u-1)\le2\log L\),
use the coordinates of \eqref{eq:local}. In units of \(1/L\),
the density of the output at \(s\in[0,t]\) is
\[
       \sum_{w_n\le t-s} f_n(1+(s+w_n)/L)
             =G_{p(1)}(t-s)+O(t/L),
\]
by \eqref{eq:reg}. The target density is \(F(t-s)+O(t/L)\).
The atom balances all differences in signal mass. The scaled
total variation distance is therefore at most
\(\max\{\phi(d),\nu(d)\}+O((\log L)^2/L)=E+O((\log L)^2/L)\),
since \(d<C\).

\begin{lem}\label{lem:transport}
Suppose \(t\ge2\log L\). Up to an error of absolute mass
\(O(1/L)\), the signed measure \(L(U_u-M_u)\) is the sum of
the following three measures. Both densities are on \(1\le r\le u\).
\begin{align}
   & (d-C/u)\rho(u-1)\delta_0,\label{eq:transport0}\\
   & (d-C\omega(r))a(u-r)\,dr,\label{eq:transport1}\\
   & L\omega(u)\left(G_{p(u)}(L(u-r))-F(L(u-r))\right)\,dr .
                                                           \label{eq:transport2}
\end{align}
\end{lem}

\begin{proof}
The probability added at zero is the sum of the integrals of
\(f_n(r)\rho(u-r)\) over \([1,\min(u,1+w_n/L)]\).
Replacing the integrand by \(f_n(1)\rho(u-1)\) costs in total
\(O(L^{-2}\sum_n w_n^2 n^{-2})=O(L^{-2})\).
Extending all lengths to \(w_n/L\) costs
\(O(L^{-1}\sum_{n>e^t} w_n n^{-2})=O(L^{-2})\).
Thus \eqref{eq:flux} and \eqref{eq:expandatom} give
\eqref{eq:transport0}.

Temporarily extend \(\rho\) by one on negative arguments,
and call the extension \(\rho_*\).
On \(1\le r\le u\), sum
\[
             f_n(r+w_n/L)\rho_*(u-r-w_n/L)
\]
over \(n\). The functions \(H_n(r)=f_n(r)\rho_*(u-r)\) on
\([1,\infty)\) satisfy \(\Var(H_n')\ll n^{-2}\) uniformly
by \eqref{eq:reg} and Lemma~\ref{lem:bounds}. The expansion
of a translate to first order therefore has summed \(L^1\)
error \(O(L^{-2})\), by the integral inequality used in
Section~\ref{sec:forward}. Hence the displayed sum is
\[
 \omega(r)\rho(u-r)+\frac dL a(u-r)+O_{L^1}(L^{-2}).
\]
In this calculation the derivative falling on the first
factor cancels by \eqref{eq:flux}.

To recover the actual output density we must now remove terms
with \(w_n>L(u-r)\). In those terms \(\rho_*=1\).
Replacing \(f_n(r+w_n/L)\) there by \(f_n(u)\) costs in total
\(O(L^{-2}\sum_n w_n^2n^{-2})\) by the length of the interval
affected and \eqref{eq:reg}. The sum to remove is thus
\(\omega(u)(1-G_{p(u)}(L(u-r)))\) up to that error.
In \eqref{eq:expanddensity} one can likewise replace
\(\omega(r)\psi(L(u-r))\) by \(\omega(u)\psi(L(u-r))\),
at \(L^1\) cost \(O(L^{-2})\). Subtracting the target proves
\eqref{eq:transport1} and \eqref{eq:transport2}.
\end{proof}

\subsection{The range beyond two}

For \(1<u\le2\) the interior term \eqref{eq:transport1}
vanishes. As the atom accounts for the net difference of
the non-atomic masses, the scaled error is bounded by
\[
      \max\{u^{-1}\phi(du),u^{-1}\nu(du)\}+O(1/L)\le E+O(1/L).
\]
The first quantity in the maximum decreases with \(u\) and the
second increases by convexity of \(\nu\) and \(\nu(0)=0\).
This is where balancing the two endpoints in
\eqref{eq:balance} enters the upper bound.

When \(u\ge2\) the atom has an excess in \eqref{eq:transport0}.
Consider the mass missing from the target. Since
\(\omega(r)\le0.568<d/C\) for \(r\ge2\), the scaled shortage
is at most
\begin{equation}\label{eq:beyond}
     H(\omega(u))+
       \int_1^{\min(u-1,C/d)}
             (C/r-d)a(u-r)\,dr+O(1/L),
      \qquad H(b)=b\nu(d/b).
\end{equation}
We show that the gain from \(\omega(u)>1/2\) pays for the
integral. The calculation near two requires some precision.

Write \(s=\min(u-2,C/d-1)\). Since \(a\le1\), the integral
is at most \(C\log(1+s)-ds\). We have \(H(1/2)=E\),
\(H'(b)=-K_0(d/b)\le0\), and on \([1/2,1]\)
\[
 H''(b)=\frac{(d/b)^2}{bD'(D^{-1}(d/b))}<1.78
\]
by Lemma~\ref{lem:numbers}. Taylor's inequality gives
\begin{equation}\label{eq:gain}
       E-H(\omega(u))\ge 0.316 v-0.89v^2,\qquad
                        v=\omega(u)-1/2.
\end{equation}

First let \(u=2+h\), \(0\le h\le0.22\). On this interval
\[
       v=\frac{\log(1+h)-h/2}{2+h},\qquad
               h/4-3h^2/8\le v\le h/4.
\]
The right side of \eqref{eq:gain} is at least
\(0.079h-(0.316\cdot3/8+0.89/16)h^2\).
For \(h\le C/d-1\) this dominates
\[
          (C-d)h-(C/2)h^2+(C/3)h^3\ge C\log(1+h)-dh.
\]
Indeed \(C-d<0.075\) and
\(0.316\cdot3/8+0.89/16+0.423\cdot0.22/3<0.422/2\).
For \(C/d-1\le h\le0.22\) the bound for the integral stays
fixed and \(\omega(2+h)\) is increasing. Thus the comparison
persists.

For \(u\ge2.22\), we have \(\omega(u)\ge0.538\).
On \([2.22,3]\) check the two endpoints using the explicit
formula. On \([3,3.22]\) use \(u\omega(u)\ge3\omega(3)+(u-3)/2\),
and propagate the bound by \eqref{eq:omega}.
As \(0.038\le v\le0.068\), the gain in \eqref{eq:gain}
is at least \(0.316\cdot0.038-0.89\cdot0.038^2>0.0107\).
The integral in \eqref{eq:beyond} is at most
\[
          C\log(C/d)-C+d
          \le0.423\log(0.423/0.348)-0.423+0.348<0.008.
\]
This finishes the upper bound in \eqref{eq:e} and the proof
of Theorem~\ref{thm:main}.

\section{What every asymptotically optimal rule must do}\label{sec:necessary}

We give a consequence of sharpness. It concerns the actual
movement of the observations by a kernel. For a list of points
in the units of Section~\ref{sec:intro}, let \(r\) denote its sum,
with \(r=0\) for an empty list. A sequence of rules is called
asymptotically optimal if the supremal error is at most
\((A+o(1))/L\) or \((E+o(1))/L\), in the respective direction.

\begin{thm}\label{thm:forced}
Let \([a_y,b_y]\subset[1,2]\), with \(L(b_y-a_y)\to\infty\)
and \(a_y,b_y\to j\in\{1,2\}\).
Write \(r_{\rm in},r_{\rm out}\) for the sums at input and output.
\begin{enumerate}
\item If \(j=1\), feed an asymptotically optimal rule from
\(\Pexp\) to \(\Qexp\) one prime \(p\), sampled with
probabilities proportional to \(1/p\) on
\(y^{a_y}<p\le y^{b_y}\). Then
\[
       L(r_{\rm out}-r_{\rm in})\ \Longrightarrow\
       (1-A/w)\delta_0+(A/w)\delta_w,\qquad w=\log2 .
\]
At an empty input the probability of a nonempty output is
\((A+o(1))/L\).
\item For either \(j\), feed an asymptotically optimal rule
from \(\Qexp\) to \(\Pexp\) one point chosen uniformly on
\([a_y,b_y]\). Then \(L(r_{\rm in}-r_{\rm out})\) converges
in distribution to the law with distribution function
\(G_{D^{-1}(jd)}\). At an empty input the probability of a
nonempty output is \(o(1/L)\).
\end{enumerate}
In both single-input tests the output has exactly one entry
with probability tending to one.
\end{thm}

The rules need only be asymptotically optimal on the restricted
range \(y\le x\le y^2\). The assertions average over the stated
inputs. They give no pointwise guarantee at a specified prime.

\subsection{Equality in the overshoot bound}

We first prove the shift statements for the reduced observations
on \(\{0\}\cup[1,\infty)\). In either direction we can turn
a rule on lists into a rule on these observations by reconstructing
the input list and reducing the output. This uses the
parameter-independent kernels of Propositions~\ref{prop:stat}
and~\ref{prop:model}. It adds at most \(O(e^{-c\sqrt L})\) to
the error at integer bounds, and \eqref{eq:interpolation}
extends the resulting bound to all \(1\le u\le2\). We return
to the actual list inputs at the end of the proof.

First work from \(M_u\) to \(Q_u\) in the coordinates of
\eqref{eq:local}. Use \([\alpha,\lambda]=
[L(a_y-1),L(b_y-1)]\), \(T=\lambda-\alpha\), and \(S=\sqrt T\).
Thus \(\lambda=o(L)\) and \(T\to\infty\).
Put \(k=LK_\star([0,\infty))\). At \(t=0\) we have \(k\le D_0\),
where \(D_0\le A+o(1)\) is the scaled error on this parameter
range, enlarged by \(o(1)\) for \eqref{eq:interpolation} if
necessary. For \(\alpha\le t\le\lambda\) keep only the part
\(O'_t\) of \(O_t\) with \(s\ge\alpha\). The proof of
\eqref{eq:overshoot} gives
\[
       \frac1T\int_\alpha^\lambda O'_t\,dt
             \le D_0+k-C+o(1),
\]
since \(f=1+o(1)\) uniformly up to \(\lambda\).

Redo the second test with outputs in
\([\max(\alpha,t-S),t]\). The atom and all inputs \(s<\alpha\)
supply only \(O(S)\) in the integrated inequality. Indeed, at
parameter \(\alpha\) the target has zero mass in
\([\alpha,\infty)\), so
\(\int_0^\alpha f(s)K_s([\alpha,\infty))\,ds\le2D_0\)
by \(F\ge1/2\). Each output is used for a time of at most \(S\).
For \(\alpha\le s\le\lambda\), put \(m_s=\min(S,\lambda-s)\).
Let \(R_s(v)\) denote the integrated contribution of a fixed output
\(v\), with \(f(s)\) omitted. It is zero for \(v=\star\) or
\(v\notin[\alpha,\lambda]\), and otherwise equals the integral
in the proof of \eqref{eq:twoevents} with upper limit \(\lambda\).
Write \(J_s(v)\) for the corresponding overshoot integral, zero
at \(\star\) and equal to \(J(\min((v-s)_+,\lambda-s))\) elsewhere.
Then
\[
           Z_s(v)=J(m_s)+\beta J_s(v)-R_s(v)\ge0 .
\]
Equivalently, \eqref{eq:twoevents} with its slack retained gives
\begin{equation}\label{eq:slack}
 C+\frac1T\int_\alpha^\lambda f(s)\int Z_s(v)K_s(dv)\,ds
    \le D_0+\frac{\beta}T\int_\alpha^\lambda O'_t\,dt+o(1)
    \le D_0+\beta(D_0+k-C)+o(1).
\end{equation}
Here \(T^{-1}\int f(s)B(m_s)\,ds=C+o(1)\).
Because \(A+\beta(2A-C)=C\) and \(k\le D_0\le A+o(1)\),
we must have \(k\to A\), the average slack tends to zero,
and the average overshoot tends to \(2A-C\).

Choose \(s\) uniformly on \([\alpha,\lambda]\), then \(v\) by
the kernel. The factor \(f(s)=1+o(1)\) can be removed in these
bounded averages of nonnegative functions. For \(s\le\lambda-S\)
and \(\alpha\le v<s\), the slack is at least
\(\tfrac12\min(S,s-v)\) by \(F\ge1/2\). For an output outside
the interval or at \(\star\) it is at least \(J(S)\) on this
same input range. The discarded input range has probability
\(S/T\). For \(s<v\le\lambda\) the slack is at least
\[
             \beta J(v-s)-B(v-s)=J(v-s)/b_*-(v-s).
\]
This function is positive except at displacements zero and \(w\),
by strict concavity between the endpoints used in
\eqref{eq:forwardid}. It grows linearly at infinity.
Also \(J_s(v)\le Z_s(v)/\beta\) for outputs above \(\lambda\).
Consequently the displacement concentrates on \(\{0,w\}\) and
the large values of \(J_s(v)\) have vanishing contribution to the
mean. Since \(J(w)=1/2\), the limiting weight at \(w\) is
\(2(2A-C)=A/w\).

\subsection{Equality in the reverse tests}

Next take a rule \(T\) from \(Q_u\) to \(M_u\), with
\(D_0\le E+o(1)\), on the same restricted parameter range.
Use \(m(u)\) from \eqref{eq:atommono}. For every fixed
\(1<c_0<2\) one has \(m(c_0)\to d\).
Indeed if \(m(c_0)\le d-\eps\) along a subsequence, the first
test following Lemma~\ref{lem:dual} improves its lower bound
by \((1-D^{-1}(d))\eps\). The second test likewise excludes
\(m(c_0)\ge d+\eps\). Hence for any compact subinterval
\([c_1,c_2]\subset(1,2)\), by \eqref{eq:atommono},
\[
    L T_0([1,\infty))=o(1),\qquad
                L\int_{c_1}^{c_2} T_s\{0\}\frac{ds}s=o(1).
\]
For the first assertion take \(c_1<c_2\), so that
\(\rho(c_1)>\rho(c_2)\). We also have
\(L\int_1^{c_2}T_s\{0\}\,ds/s\to d\).

Write \([a,b]=[a_y,b_y]\), \(h=b-a\). We describe the averaged
density near the upper edge for an arbitrary such rule.
Since \(\TV(TQ_u,Q_u)=O(1/L)\) uniformly on \([1,2]\), we have,
for \(1\le c\le2\),
\begin{equation}\label{eq:crossings}
 \int_1^c T_s((c,\infty))\,\frac{ds}s+
 \int_c^2 T_s([1,c])\,\frac{ds}s+
 \int_1^2 T_s\{0\}\,\frac{ds}s=O(1/L).
\end{equation}
The first term is bounded by testing at \(c\), and the second
by subtracting the laws at \(c\) and \(2\) on \([1,c]\),
where the two \(Q\)-masses agree. The correction involving
\(T_0([1,c])\) is \(o(1/L)\).
The last bound follows from \eqref{eq:atommono} at \(2\).
These estimates also control mass sent to the two endpoints
of a band, since the output of \(TQ_2\) on any nonzero singleton
has mass \(O(1/L)\).

Take \(s\) uniform on \([a,b]\), let \(r\) be the output, and
put \(G_L(z)=\Prb(L(s-r)\le z)\).
In the following observation we average over the \emph{parameter}
\(u\) uniformly on \([a,b]\). Restrict the simulated output
to \(r\ge1\), form \(z=L(u-r)\) and multiply the averaged
measure by \(L\). On each fixed bounded
\(z\)-interval the resulting density is
\begin{equation}\label{eq:limitcdf}
                 j^{-1}G_L(z)+o(1)
\end{equation}
uniformly, where \(j\) is the limiting endpoint of the band.
Indeed the part coming from inputs \(s\ge1\), by changing
variables in the \(u\)-integral first, has density
\[
  \frac1h\int_1^2\int_{r\ge1}
    \ind_{a\le r+z/L\le b}\ind_{s\le r+z/L}\,T_s(dr)\frac{ds}s.
\]
Inputs at zero add at most \(T_0([1,\infty))/h=o(1)\).
Moving the output interval back to \([a,b]\) changes the
display by \(O((1+|z|)/(Lh))\), using \(TQ_2\) on two
endpoint intervals. Replacing the output restriction by an
input restriction to \([a,b]\) has cost \(O(1/(Lh))\)
by \eqref{eq:crossings}. Now \(1/s=1/j+o(1)\) there, and
the remaining inequality is \(L(s-r)\le z\), proving
\eqref{eq:limitcdf}. No density is assumed for an individual
transition \(T_s\).

The analogous target density is
\(j^{-1}F(z)\ind_{z\ge0}+o(1)\), putting \(F=0\) at negative
arguments. This follows from \eqref{eq:local}, since the
restriction \(u-z/L\ge1\) loses at most
\(O(|z|/(Lh))\) of the parameters. The mean scaled target
correction at the atom is \(C/j+o(1)\) by
\eqref{eq:expandatom}, as \(Lh\to\infty\).

On any subsequence, pass to a further subsequence along which
\(G_L\) converges almost everywhere to a nondecreasing \(G\)
in \([0,1]\), using compactness on the extended real line.
In case \(j=1\), monotonicity gives \(m(u)\le d+o(1)\)
throughout the band. Thus at least \(C-d+o(1)\) of the
scaled shortage is at the atom on average.
In case \(j=2\), at least \(d-C/2+o(1)\) of the scaled excess
is there. The positive and negative masses of the averaged
difference on the \(z\)-axis are bounded by the respective
averages before mixing. Integrating \eqref{eq:limitcdf}
on compact intervals and then letting them increase to
\(\R\) gives
\begin{equation}\label{eq:forcedloss}
  \int_\R [G-F]_+\le\phi(jd),\qquad
  \int_\R [F-G]_+\le\nu(jd).
\end{equation}
For example the bounds for \(j=1\) are \(E\) and \(E-C+d\),
and for \(j=2\) they are \(2E-2d+C\) and \(2E\), respectively.
Finiteness excludes mass at either infinity.

To see uniqueness, take \(p=D^{-1}(jd)\).
Among nondecreasing functions the functional
\[
       p\int [G-F]_++(1-p)\int[F-G]_+
\]
is minimized uniquely up to null sets by \(G_p\).
On the negative half-line the minimizer is zero.
On \([\log n,\log(n+1))\) the convex integrand at
\(G_p\) has derivative \(g_p\) almost everywhere. Therefore
the increase from \(G_p\) is at least
\(\int g_p(G-G_p)\) on this interval. It is nonnegative
since \(g_p\) has mean zero and is nondecreasing there.
Equality forces \(G\) constant almost everywhere on the
interval, because the averages on its initial and terminal
parts must agree. Among constants the crossing at fraction
\(p\) is uniquely optimal by strict decrease of \(F\).
Thus \eqref{eq:forcedloss} implies \(G=G_p\) almost everywhere.
The limit is the same on every subsequence, proving the
asserted convergence for the reduced laws.

\subsection{Returning to the lists}

For a forward rule on lists, first use the reverse cell kernel
of Proposition~\ref{prop:model} on \(M_u\), apply the rule and
sum its output. The resulting rule satisfies the hypotheses
just proved. A uniform input on \([a_y,b_y]\) corresponds to
uniform \(s\) on \([\alpha,\lambda]\) in the forward argument.
The law of the resulting integer is within \(o(1)\) in total
variation of the stated reciprocal prime law. Indeed only
primes occur in these cells for large \(y\),
\(\omega=1+o(1)\) there, and \eqref{eq:cell} gives cell masses
equal to the cell length times \(1+o(1)\), uniformly.
The two boundary cells have negligible relative mass since
\(L(b_y-a_y)\to\infty\). The change in \(Lr_{\rm in}\)
within a cell tends to zero. Also the probability of an
output with two or more points tends to zero. Test the original
rule at \(x=\lceil y^{b_y}\rceil\le y^2\), where each prime
in the band has mass at least \(1/(2p)\), the continuous
target has at most one point and the error is \(O(1/L)\).
The total reciprocal mass of the band is
\((1+o(1))(b_y-a_y)\). Empty outputs are negligible by the
displacement conclusion.

In the reverse direction the conditional law of the list
given a sum between one and two is a singleton almost surely.
Use Proposition~\ref{prop:stat} to recover the input list,
then the rule and the forward cell kernel on its product.
The change in \(Lr_{\rm out}\) is again negligible. To bound the
probability of an output with two or more prime factors,
take \(x_2=\fl{y^2}\) and \(u_2=\log x_2/L\).
At this bound the arithmetic target has at most one prime
factor above \(y\). Since
\[
        \TV(Q_{u_2},Q_2)=\log(2/u_2)\ll 1/(y^2 L)
\]
for large \(y\), contraction shows that the probability of
two or more factors after simulating from \(Q_2\) is
\(O(1/L)\). On \([a_y,b_y]\) the input density of \(Q_2\)
is \(1/r\ge1/2\), so under the uniform input the probability
is \(O(1/(L(b_y-a_y)))=o(1)\). Empty outputs are negligible
as before. Both cell kernels preserve the distinction between
the atom and a nonempty list. This proves Theorem~\ref{thm:forced}.

\section{The optimal test of two specified bounds}\label{sec:testing}

We return to the excess \(B_y(x,X)\) in \eqref{eq:excess}.
It is zero when \(x\le y\), since the smaller law is concentrated
on the product one. For \(x>y\) write
\[
       u=\frac{\log x}L,\qquad v=\frac{\log X}L,\qquad
       c=X/x,\qquad \theta=\rho(v-u).
\]
The surplus of the second law on the common support has a
particularly simple description in the model of
Proposition~\ref{prop:model}.

\begin{thm}\label{thm:profile}
Uniformly for \(y<x\le X\), with some absolute \(c_2>0\),
\begin{align}
 B_y(x,X)
    &=\int_{\max(1,u-1)}^u
          \omega(r)[D_L(v-r)-D_L(u-r)]_+\,dr
            +O(e^{-c_2\sqrt L})\label{eq:allorders}\\
    &=\frac{\omega(u)}L
        \int_{y/x}^1\left[\frac{\theta}c\fl{c/t}-\fl{1/t}\right]_+dt
               +O\left(\frac{(1+\log L)^2}{L^2}\right).\label{eq:profile}
\end{align}
\end{thm}

\begin{proof}
Applying the kernels in Proposition~\ref{prop:model} in each
direction shows that
\[
       |\TV(\mu_X,\mu_x)-\TV(M_v,M_u)|\ll e^{-c_2\sqrt L}.
\]
Indeed each kernel contracts total variation and contributes
at most twice its uniform error. The forward kernel also gives
\(
 |\mu_X((x,\infty))-M_v((u,\infty))|\ll e^{-c_2\sqrt L}
\)
after decreasing \(c_2\) if needed. Only the cell containing
\(u\) can change the threshold test in passing from the product
to the randomized observation. Its mass is bounded by the length
of the cell plus the approximation error, since the randomized
output stays in that cell and \(M_v\) has density at most one
there. The atom and the range \(1\le r\le u-1\) have no excess
under \(M_v\) by monotonicity of \(D_L\) on \([1,\infty)\).
This proves \eqref{eq:allorders}.

Set \(t=\exp(L(r-u))\) in \eqref{eq:allorders}. The integral is
\begin{equation}\label{eq:tint}
 \frac1L\int_{\max(y/x,1/y)}^1
    \omega\left(u+\frac{\log t}L\right)
    \left[\frac{D_L(\log(c/t)/L)}t-\fl{1/t}\right]_+dt.
\end{equation}
The bracket is at most \(\fr{1/t}\), since \(D_L\le1\).
The same bound holds for the bracket in \eqref{eq:profile}.
Thus \(t<1/L\) costs \(O(L^{-2})\), and we may freeze \(\omega\)
at \(u\) at the same cost by its Lipschitz bound.
For \(1/L\le t\le1\), the two brackets agree if \(c/t<y\).
Otherwise \eqref{eq:DL} and the Lipschitz bound on \(\rho\)
give
\[
      \abs{D_L(\log(c/t)/L)-\theta}\ll(1+\log L)/L .
\]
Also \(1/c\le1/(yt)\) in this case. The resulting integral error
is \(O((1+\log L)^2/L^2)\). This proves \eqref{eq:profile}.
\end{proof}

\sv{A fixed ratio}
If \(x/y\to\infty\), \(u\to1\) and \(X=kx\) for a fixed
positive integer \(k\), then
\begin{equation}\label{eq:ratio}
     LB_y(x,kx)\longrightarrow 1+\log k-\sum_{j=1}^k\frac1j .
\end{equation}
In particular the limit at \(k=2\) is \(\log2-1/2\).
Indeed \(\fl{k/t}/k-\fl{1/t}\) is nonnegative. Its integral on
\([\eps,1]\) is the integral of \(\fl{1/t}\) on
\([\eps/k,\eps]\) minus that on \([1/k,1]\). Now apply
\eqref{eq:J} or integrate between reciprocal integers.
This gives an example where a test on the old support improves
on testing only whether the product is too large.

\sv{The first-order maximum}
In general \(\int_0^1\fr{1/t}\,dt=C\). It follows that
\(LB_y^*\le C+o(1)\), with equality in the limit by
\(x=\fl{yL}\) and \(X=\fl{x\sqrt y}\). For this choice the
integrand in \eqref{eq:profile} tends pointwise to \(\fr{1/t}\)
and \(\omega(u)\to1\). Conversely a pair with
\(LB_y(x,X)\to C\) must have \(x>y\) and \(u\to1\).
Indeed \(\omega\) is bounded away from one outside any
neighborhood of one on \([1,\infty)\).

\begin{prop}\label{prop:profileI}
For \(1<b\le y^{1/8}\) put
\begin{equation}\label{eq:profileI}
           I_L(b)=\int_1^b\frac{\fr{r}}{r^2(L+\log(b/r))}\,dr .
\end{equation}
For \(y<x\le y^{9/8}\) one has, uniformly,
\begin{equation}\label{eq:maxI}
   \sup_{X\ge x}B_y(x,X)
       =B_y(x,\fl{x\sqrt y})+O(e^{-c_2\sqrt L})
       =I_L(x/y)+O(e^{-c_2\sqrt L}),
\end{equation}
possibly with a smaller \(c_2>0\).
\end{prop}

\begin{proof}
In \eqref{eq:tint} use the upper bound \(\fr{1/t}\) for the
bracket. For \(X=\fl{x\sqrt y}\) we have \(c/t\le y^{5/8}\)
throughout the integral. Hence the bracket is
\([\fl{c/t}/c-\fl{1/t}]_+\), within \(1/c\) of its upper bound.
Since \(\omega(s)=1/s\) in the range used here, changing
\(t\) to \(1/r\) gives exactly \eqref{eq:profileI} for the bound.
\end{proof}

\section{The integer effect in the best pair of bounds}\label{sec:lattice}

The function in \eqref{eq:profileI} has a small oscillation as
\(b\) passes from one integer to the next. The size of that
oscillation matters if we optimize over both bounds.
For \(j\ge0\) put
\[
        C_j=\int_1^\infty\frac{\fr r(\log r)^j}{r^2}\,dr,
                 \qquad C_0=C .
\]
For \(s\) of order \(L\), define
\begin{align}
 P_L(s)&=\sum_{j=0}^3\frac{C_j}{(L+\log s)^{j+1}}
       -\frac1{2s}\left(\frac1L+\frac1{L^2}+\frac2{L^3}\right)
       +\frac1{12s^2L},\label{eq:P}\\
 s_L&=\frac L{2C}+\frac{1+2\log(L/(2C))}{2C}
                       -\frac{C_1}{C^2}-\frac13.\label{eq:center}
\end{align}

\begin{thm}\label{thm:lattice}
For absolute constants \(0<c_3<c_4\) and some \(c_5>0\),
\begin{align}
 B_y^*
  &=\max_{\substack{m\in\N\\c_3L\le m\le c_4L}} I_L(m)
                                +O(e^{-c_5\sqrt L})\label{eq:disc}\\
  &=P_L(s_L)-\frac{2C^3}{L^4}\dist(s_L,\Z)^2
                         +O\left(\frac{(1+\log L)^2}{L^5}\right).
                                                       \label{eq:osc}
\end{align}
\end{thm}

We give the argument since maximizing a smooth approximation
without first locating the corners would miss the last term.
Equation~\eqref{eq:osc} describes the value of the optimum
even near a tie. It need not identify an exact maximizing integer.

\subsection{Localization and convexity between integers}

By the first-order maximum in Section~\ref{sec:testing} we
may restrict attention to \(y<x\le y^{9/8}\) for all large \(L\).
Write \(b=x/y\) and
\(C(b)=\int_1^b\fr r\,dr/r^2\) within this section.
Uniformly in the restricted range,
\[
       I_L(b)=\frac{C(b)}{L+\log b}+O(L^{-2}),\qquad
       C-C(b)=\frac1{2b}+O(b^{-2})\asymp\frac1b .
\]
The first error is bounded by \(C_1/L^2\). For the second
integrate by parts against a bounded primitive of \(\fr r-1/2\).
Taking \(b\sim L\) gives \(C/L-C\log L/L^2+O(L^{-2})\).
Therefore any pair within \(L^{-2}\) of the supremum must satisfy
\[
       \frac{C\log b+L(C-C(b))}{1+\log b/L}\le C\log L+O(1).
\]
First \(\log b=O(\log L)\), as the denominator is at most \(9/8\).
Then \(C\log(b/L)+c_6L/b\le O(1)\) for some \(c_6>0\).
Thus \(b\asymp L\).

Write \(J_j(b)\) for the integral in \eqref{eq:profileI} with
power \(j\) on the factor \(L+\log(b/r)\) in the denominator.
For nonintegral \(b\) the derivatives are
\[
 \begin{aligned}
 I_L'(b)&=\frac{\fr b}{b^2L}-\frac{J_2(b)}b,\\
 I_L''(b)&=\frac1{b^2L}-\frac{2\fr b}{b^3L}
        -\frac{\fr b}{b^3L^2}+\frac{J_2(b)+2J_3(b)}{b^2}.
 \end{aligned}
\]
The second derivative is positive throughout \(b\asymp L\)
for large \(L\). The maximum on any unit interval with integer
endpoints in this range lies at an endpoint. Conversely an integer
\(m\asymp L\) can be realized up to \(O(1/y)\) by taking \(x\)
nearest to \(my\), with cost \(O(1/y)\) in the integral by the
bounds on the two one-sided derivatives. This proves
\eqref{eq:disc} by Proposition~\ref{prop:profileI}, choosing
the constants wide enough to contain the two neighbors of
every relevant \(b\).

\subsection{Evaluating the corners}

For integers \(m\asymp L\) we claim
\begin{equation}\label{eq:corners}
                    I_L(m)=P_L(m)+O(L^{-5}).
\end{equation}
Expand \(1/(L+\log m-\log r)\) through degree three in
\(\log r\) on \([1,m]\). The integrated remainder is bounded
by \(C_4/L^5\). Extending the four moment integrals to infinity
gives the sum in \eqref{eq:P}, from which we must subtract
the four tails. In the tails set \(z=\log(r/m)\) and use
\[
 \sum_{j=0}^3\frac{(\log m+z)^j}{(L+\log m)^{j+1}}
           =\frac1L+\frac z{L^2}+\frac{z^2}{L^3}
                         +O\left(\frac{(1+z)^3}{L^4}\right).
\]
This is a bound on the coefficients of a polynomial. For instance
the error in the constant coefficient is
\(O((\log m)^4/L^5)\), and the others follow by differentiating
the finite sum at zero. No infinite expansion for \(r>m\)
is used. The integrated error is \(O(1/(mL^4))\).

Put \(A_j(m)=\int_m^\infty \fr r(\log(r/m))^j\,dr/r^2\).
The required estimates are
\begin{align*}
 A_0(m)&=\sum_{l=1}^m\frac1l-\log m-\gamma
             =\frac1{2m}-\frac1{12m^2}+O(m^{-4}),\\
 A_1(m)&=\frac1{2m}+O(m^{-3}),\qquad
 A_2(m)=\frac1m+O(m^{-2}).
\end{align*}
The first follows from \eqref{eq:J} and Euler--Maclaurin.
For the others the constant part \(1/2\) of \(\fr r\)
gives the displayed main terms. For the remainder integrate by
parts against a periodic mean-zero primitive of \(\fr r-1/2\).
For \(A_1\) the weight vanishes at \(m\), so one can integrate
a second time, with boundary term and integral of the absolute
second derivative both \(O(m^{-3})\). Substituting in the tails
gives \eqref{eq:corners}.

\subsection{An expansion at the continuous center}

On each compact subinterval of \(v>0\), with two derivatives,
\[
      L^2(P_L(Lv)-C/L)+C\log L
             \longrightarrow -C\log v+C_1-\frac1{2v}.
\]
The limit has a unique maximum at \(v_0=1/(2C)\) with
second derivative \(-4C^3\) there. Choose \(c_3<v_0<c_4\)
in \eqref{eq:disc}. It follows from \eqref{eq:corners} that
the maximizing integers satisfy \(m/L\to v_0\). The same
conclusion holds for \(b/L\) for any pair within \(o(L^{-2})\)
of the supremum by the convexity between consecutive integers.
In particular
\[
       B_y^*=\frac C L-\frac{C\log L}{L^2}
          +\frac{C_1-C+C\log(2C)}{L^2}+o(L^{-2}).
\]
Conversely, if \(b/L\to v_0\), the nearest integer \(m\)
has the same limiting ratio. The formula for \(I_L'\) gives
\(I_L(b)-I_L(m)=O(L^{-3})\), since \(J_2(b)\le C/L^2\).
By \eqref{eq:corners} and the compact convergence just proved,
\(I_L(m)=B_y^*+o(L^{-2})\). The choice of \(X\) in
\eqref{eq:maxI} now proves the converse in Theorem~\ref{thm:binary}.

For the finer expansion differentiate \eqref{eq:P} to obtain
\[
 sP_L'(s)=-\sum_{j=0}^3\frac{(j+1)C_j}{(L+\log s)^{j+2}}
       +\frac{1/L+1/L^2+2/L^3}{2s}-\frac1{6s^2 L}.
\]
On substituting \(s=L/(2C)+z\) with \(z=O(\log L)\), the
terms of order \(L^{-2}\) cancel. The coefficient of \(L^{-3}\)
becomes
\[
         2C\log(L/(2C))-2C_1+C-2C^2z-2C^2/3.
\]
Setting it to zero gives \eqref{eq:center}. Hence
\[
 P_L'(s_L)\ll\frac{(1+\log L)^2}{L^5},\qquad
 P_L''(s_L)=-\frac{4C^3}{L^4}+O\left(\frac{1+\log L}{L^5}\right).
\]
Also \(P_L'''(s)\ll L^{-5}\) for \(s\asymp L\).
In a fixed small neighborhood of \(s/L=v_0\) we have
\(-P_L''(s)\gg L^{-4}\). Comparing to the nearest integer
to \(s_L\), this concavity bound and \eqref{eq:corners} force
any maximizing \(m\) to satisfy \(m=s_L+O(1)\). Taylor expansion
on this bounded range proves \eqref{eq:osc}. Indeed the best
quadratic term is obtained at a nearest integer, and the errors
are uniform even when the two nearest values are nearly equal.

The distance term in \eqref{eq:osc} cannot be replaced by a
constant at this precision. The center \(s_L\) is continuous,
eventually increasing and unbounded, so it takes both integral
and half-integral values along sequences tending to infinity.
Even if \(y\) is restricted to integers, rounding \(y\) changes
the center by only \(O(1/y)\).

\appendix
\section{Enclosures for the reverse constant}\label{sec:constants}

We give rational bounds for Lemma~\ref{lem:numbers} to make
the comparison near \(u=2\) reproducible. Only the few
inequalities stated in that lemma and \(0.422<C<0.423\)
are needed. All decimal endpoints in this appendix are rational.

Put \(M=32768\). For \(n>M\) use
\[
 \frac1{M+2}\le\sum_{n>M}l_n^2\le\frac1M,\qquad
                \sum_{n>M}l_n^3\le\frac1{2M^2},
\]
by \(1/(n+1)\le l_n\le1/n\) and integral comparison.
For \(z\ge0\) we have
\[
  z-z^2/2\le 1-e^{-z}\le z,\qquad
  z^2/2-z^3/3\le1-(1+z)e^{-z}\le z^2/2.
\]
The second pair follows by integrating \(te^{-t}\).
Thus after summing to \(M\) in \eqref{eq:D} and \eqref{eq:N}
we can add the respective intervals
\begin{equation}\label{eq:tails}
   p\left[\frac1{M+2},\frac1M\right]+\left[-\frac1{4M^2},0\right],
 \qquad
   \frac{p^2}2\left[\frac1{M+2},\frac1M\right]
                          +\left[-\frac1{6M^2},0\right].
\end{equation}
Take \(C=D(1)-N(1)\) by \eqref{eq:V}.

The calculations in the table give enclosures outward to nine
decimal places. Each column refers to one pair \(p,q\).
\begin{center}
\begin{tabular}{lcc}
\hline
 & \(p=0.3891455,\ q=0.859004\)&\(p=0.3891462,\ q=0.859005\)\\
\hline
\(D(p)\)& \([0.348347198,0.348347200]\)&\([0.348347771,0.348347773]\)\\
\(D(q)/2\)& \([0.348347273,0.348347275]\)&\([0.348347608,0.348347610]\)\\
\(V(p)\)& \([0.140223504,0.140223509]\)&\([0.140223153,0.140223159]\)\\
\(N(q)/2\)& \([0.140223240,0.140223242]\)&\([0.140223528,0.140223530]\)\\
\hline
\end{tabular}
\end{center}
In the first column \(D(p)<D(q)/2\) and \(V(p)>N(q)/2\), so
\(\phi(D(p))>\nu(2D(p))/2\). In the second column both inequalities
are reversed. The enclosures for \(d,E\) follow by
\eqref{eq:derivatives}. Further,
\(D'(p)\ge\sum_{n\le16}l_n^2 n/(n+1)>0.55\).
The function \(K_0(v)\) increases since \(K_0'(v)=v\nu''(v)\).
At \(q=0.859\), the same procedure gives \(D(q)<0.696693\)
and \(qD(q)-N(q)>0.3180\). In particular \(D(q)<2d\), so
\(K_0(2d)>0.316\).

Here are full instructions for obtaining the stated bounds.
Use interval endpoints on the grid \(10^{-23}\Z\), rounding
outwards after each arithmetic operation. For each \(1\le n\le M\)
set \(a=2n+1\) and use
\[
     2\sum_{j=0}^{31}\frac{1}{(2j+1)a^{2j+1}}
          \ \le\ l_n\ \le\
     2\sum_{j=0}^{31}\frac{1}{(2j+1)a^{2j+1}}+\frac{3}{a^{65}}.
\]
The formula is the series for \(2\operatorname{arctanh}(1/a)\).
One can stop earlier when the next power of \(a\) exceeds
\(4\cdot10^{23}\), adding one grid unit to the upper endpoint.
For \(z=p l_n\), start \(t_0=1\) and form \(t_j=t_{j-1}z/j\).
Enclose \(e^{-z}\) by the sums of \((-1)^j t_j\) through degrees
25 and 26, or use two consecutive degrees once the last term
is at most one grid unit. Use the odd partial sum for the lower
bound. Accumulate \(l_n(1-e^{-z})\) and \(1-(1+z)e^{-z}\),
then apply \eqref{eq:tails}. In particular this gives
\(0.422784333<C<0.422784337\).
No values of \(\rho\) or \(\omega\) are needed in this computation.

\section*{Assistance and verification}
\addcontentsline{toc}{section}{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with
the mathematical exploration, proofs, numerical enclosures,
literature search, writing, internal review and preparation of
the files. The proofs are proposed for scrutiny. No formal
verification or independent human verification is claimed.

\end{document}